\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Improved zero-error bounds for the binary adder channel},
  pdfauthor={Obinna Okechukwu},pdfsubject={Zero-error sum capacity},
  pdfkeywords={binary adder channel, uniquely decodable codes, entropy, graph orientations}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\B}{\mathcal B}
\newcommand{\Hb}{H_{\mathrm b}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\DeclareMathOperator{\atanh}{artanh}
\DeclareMathOperator{\asinh}{arsinh}
\DeclareMathOperator{\Bin}{Bin}
\title{Improved zero-error bounds for the binary adder channel}
\author{Obinna Okechukwu}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Several senders transmit binary words and the receiver observes their
coordinatewise integer sum. For the zero-error sum capacity $C_0(t)$
of this channel with $t$ senders, we prove
$1.32043<C_0(2)<1.46015$ in Lindstr\"om's unique-sum problem,
improving the published bounds $1.31863$ and $1.48007$.
The exact value remains open. We couple two words by reading one
forwards and the other backwards. At each coordinate the two histories
are independent, so we can favour disagreements locally without changing
either word's law. A sharp inequality for pairs of bits gives the upper
bound. Coupling two partial sums gives an explicit strict gap from
ordinary sum capacity for every $t\ge2$. For the lower bounds we
enlarge short codes by binary switches. An incidence matrix separates
the switch patterns of one sender while a large fibre of the same
matrix supplies words for another. The resulting rates improve on
published constructions for $2\le t\le8$.
\end{abstract}



\section{Introduction}

For positive integers $t,n$, let each sender $j$ choose a word from a
nonempty book $A_j\subseteq\{0,1\}^n$. The books form a zero-error
code if the map
\[
 \prod_{j=1}^t A_j\longrightarrow\{0,\ldots,t\}^n,\qquad
 (x_1,\ldots,x_t)\longmapsto x_1+\cdots+x_t
\]
is injective. Addition is over the integers. Write
$R=n^{-1}\sum_j\log |A_j|$ for the sum rate and $C_0(t)$ for its
supremum over all lengths and zero-error codes. All logarithms are
to base two unless denoted by $\ln$. Concatenation permits repetition
of a rate at every multiple of its length.

For two senders this is Lindstr\"om's unique-sum problem
\cite{Lindstrom}; see also Kasami and Lin \cite{KL}. The entropy
bound $3/2$ was improved by Zhang \cite{Zhang} to about $1.4884$.
Yu \cite{Yu} obtained $1.480063425539$ by iterating a projection
argument, and a length-$672$ construction of rate above $1.318639029203$.
An unpublished project log maintained by Mergen \cite{Mergen}
reports a rate above $1.319718286257$ at length $150\,552$ by adaptive
interval splitting.

\begin{theorem}\label{thm:two}
The two-sender zero-error sum capacity satisfies $C_0(2)<1.46015$.
\end{theorem}

Let $H$ denote Shannon entropy in bits and set $h_j=H(\Bin(j,1/2))$.
For comparison, the sum capacity with vanishing average error is
$h_t$ \cite[Theorem~2.1]{CW}. In particular, the subset constraints
there bound every $k$-sender subtotal by $h_k$ and permit equal rates
$h_t/t$: the increments $h_{j+1}-h_j$ decrease, since adding an
independent fair bit to a sum cannot increase the information it
carries about a given summand.

\begin{theorem}\label{thm:all}
For every integer $t\ge2$, we have $C_0(t)\le U_t<h_t$, with the
explicit $U_t$ of \eqref{eq:Ut}.
\end{theorem}

\begin{theorem}\label{thm:rates}
For $2\le t\le8$, the last column of Table~\ref{tab:rates} gives
strict lower bounds on $C_0(t)$.
\end{theorem}

\begin{table}[ht]
\centering
\begin{tabular}{ccc}
\toprule
$t$ & Balogh et al.\ \cite[Table~1]{BNOWW} & Lower bound here\\
\midrule
2 & 1.3184 & 1.3204356\\
3 & 1.5395 & 1.5438587\\
4 & 1.7505 & 1.7514200\\
5 & 1.8970 & 1.9057883\\
6 & 2.0052 & 2.0104726\\
7 & 2.0774 & 2.0832866\\
8 & 2.1683 & 2.1684421\\
\bottomrule
\end{tabular}
\caption{Sum rates in bits per use. The middle column uses the
four-place figures in \cite{BNOWW}; for $t=2$ see also \cite{Yu,Mergen}.
The gains for $t=4$ and $t=8$ are small.}
\label{tab:rates}
\end{table}

The sum map is injective on the whole product of the books,
regardless of how the words are paired. For two senders, biasing
the sum towards one can increase its expected score by more than
the correlation costs in joint input entropy. Fang and Huang
\cite[proof of Theorem~1.1]{FH} use matrix scaling on entire sets
to couple two uniform laws in a cancellative-pair problem. Here the
pairing is specified one coordinate at a time, and the opposite
orders keep the joint law of each pair of histories fixed as the
local couplings vary. Sections~\ref{sec:coupling}--\ref{sec:groups}
give the converses.

The constructions in Sections~\ref{sec:principle}--\ref{sec:rates}
start with the books in \cite[Sections~3.1--3.7]{BNOWW}.
Balogh et al.\ enlarge books by complements and separate the cases
by weight; Yu uses weighted scores. We give individual symbols a
second version and choose scores so that a short output reveals the
sum of a hidden bit and a score. The use of distinct images against
one fibre already occurs for subset sums in
\cite[Proposition~4.2]{AKKN}. Here the matrix is a graph incidence
matrix acting on many copies of a short code, the output reveals which
columns are active, and several switches can operate at once.
The number of forests controls the gain on the bit side, while the
number of nearly balanced orientations controls the loss on the
score side. These estimates concern the sum rate, not the entire
capacity region.

\section{The opposite-order coupling}\label{sec:coupling}

Fix laws of two words $X,Y$ of length $n$ over finite alphabets.
The coordinates within each word may be dependent. Write
$P_i(\cdot\mid x_{<i})$ for the conditional law of $X_i$ given its
prefix, and $Q_i(\cdot\mid y_{>i})$ for that of $Y_i$ given its suffix.
Use arbitrary probability kernels on histories of probability zero.
For each pair of histories choose any coupling
$\gamma_i(\cdot,\cdot\mid x_{<i},y_{>i})$ of these two laws.

\begin{lemma}\label{lem:couple}
The product
\begin{equation}\label{eq:product}
 \pi(x,y)=\prod_{i=1}^n\gamma_i(x_i,y_i\mid x_{<i},y_{>i})
\end{equation}
is a joint law with the given word marginals. At each $i$ the histories
$X_{<i},Y_{>i}$ are independent and the conditional law of $(X_i,Y_i)$
given them is $\gamma_i$ almost surely. In particular
\begin{equation}\label{eq:entropy}
 H_\pi(X,Y)=\sum_i \E H(\gamma_i),
\end{equation}
where the expectation on the right uses independent histories.
\end{lemma}

\begin{proof}
In \eqref{eq:product} sum successively over $x_n,\ldots,x_{i+1}$.
At step $j$ the only factor still depending on $x_j$ is $\gamma_j$;
it sums to $Q_j(y_j\mid y_{>j})$, independent of the entire $x$ word.
Summing $y_1,\ldots,y_{i-1}$ in that order leaves the prefix factors
$P_j$. Thus the mass at $(x_{\le i},y_{\ge i})$ is
\[
 \Pr[X_{<i}=x_{<i}]\,\Pr[Y_{>i}=y_{>i}]\,
 \gamma_i(x_i,y_i\mid x_{<i},y_{>i}).
\]
Summing the current pair proves normalization and independence.
Taking $i=n$ and $i=1$ gives the two full marginals. Averaging
$-\log\pi(X,Y)$ on its support proves \eqref{eq:entropy}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.12cm,y=.85cm,>=Stealth,font=\small]
\draw[black!60,fill=black!10] (.5,.58) rectangle (4.5,1.42);
\draw[black!60,fill=black!10] (5.5,-1.42) rectangle (9.5,-.58);
\draw[black!60] (5.5,.58) rectangle (9.5,1.42);
\draw[black!60] (.5,-1.42) rectangle (4.5,-.58);
\draw[black!60] (4.5,.58) -- (5.5,.58) (4.5,-.58) -- (5.5,-.58);
\node at (2.5,1) {$x_{<i}$};
\node at (7.5,-1) {$y_{>i}$};
\draw[->,thick] (1,1.75) -- (4.95,1.75);
\draw[->,thick] (9,-1.75) -- (5.05,-1.75);
\draw[very thick,rounded corners=2pt] (4.5,-1.42) rectangle (5.5,1.42);
\node at (5,1) {$x_i$};
\node at (5,-1) {$y_i$};
\node at (5,0) {$\gamma_i$};
\draw[->] (3.6,.55) -- (4.43,.06);
\draw[->] (6.4,-.55) -- (5.57,-.06);
\node at (7.5,1) {sum out $x_{i+1}\leftarrow\cdots\leftarrow x_n$};
\node at (2.5,-1) {sum out $y_1\rightarrow\cdots\rightarrow y_{i-1}$};
\end{tikzpicture}
\caption{The two histories at a cut. Summing out the unshaded outer
blocks in the indicated orders leaves the product law on the shaded
blocks, regardless of the other couplings.}
\label{fig:cut}
\end{figure}

For a finite law $P$ and a positive law $Q$ on the same alphabet,
$H(P)\le-\sum_xP(x)\log Q(x)$: the difference is the relative entropy
$D(P\Vert Q)\ge0$ by $\ln u\le u-1$. Applying this inequality to the
output gives the form of the converse that we shall use.

\begin{lemma}\label{lem:score}
Suppose the coordinatewise map $f^n$ is injective on the product of
the two word supports. For any score $w$ on the single-letter output
alphabet $\mathcal S$,
\begin{equation}\label{eq:score}
 \sum_i\E\left[H(\gamma_i)+
     \E_{\gamma_i}w\big(f(X_i,Y_i)\big)\right]
 \le n\log\sum_{s\in\mathcal S}2^{w(s)} .
\end{equation}
\end{lemma}

\begin{proof}
Injectivity identifies the entropy of the output under $\pi$ with
\eqref{eq:entropy}. Compare its law with the product of $n$ copies
of the law proportional to $2^{w(s)}$ and rearrange.
\end{proof}

If both words were read forwards, changing the coupling at the first
letter could change the joint law of every later pair of histories.
In \eqref{eq:score} the expectation outside each bracket is fixed.
We may maximize each bracket separately.

\section{Two senders}\label{sec:two}

Take the original laws uniform on the two books. A zero-error pair
also makes $X+\1-Y$ injective, where $\1$ is the all-ones word:
a collision would give one for $X+Y$ after exchanging the two
$Y$ words. We use both maps so that a bias already present in the
independent pair helps neither sign on average.

Write $h(p)$ for the entropy of a bit of mean $p$. For $z>0$, let
\begin{align*}
 F_z(p,q)&=\max_\gamma\{H(\gamma)+z\Pr_\gamma[X_i\ne Y_i]\},\\
 B_z(p,q)&=\tfrac12\big(F_z(p,q)+F_z(p,1-q)\big)-h(p)-h(q)-z/2,
\end{align*}
where the maximum couples bits of means $p,q$. Independent bits show
$B_z\ge0$. Choose a uniform coordinate and its independent opposite
histories; denote the two conditional means by $p,q$. The chain rule
gives $\E[h(p)+h(q)]=R$. Apply \eqref{eq:score} to the two maps with
$w(s)=z\mathbf 1_{\{s=1\}}$, maximizing separately and averaging.
Complementing the second bit bijects the corresponding couplings, so
\begin{equation}\label{eq:average}
 R+\E B_z(p,q)\le L_z,\qquad L_z=\log(2+2^z)-z/2 .
\end{equation}

\subsection{The least gain at fixed entropy}

An almost deterministic bit allows little freedom to couple. The
least gain at a given total entropy is attained by making the two
entropies as unequal as possible.

\begin{lemma}\label{lem:local}
Define $f_z$ on $[0,2]$ by
\[
 f_z(s)=0\quad(0\le s\le1),\qquad
 f_z(1+h(q))=B_z(1/2,q)\quad(0\le q\le1/2).
\]
Then $f_z$ is convex and $B_z(p,q)\ge f_z(h(p)+h(q))$ for all
$p,q\in[0,1]$. For every total entropy the bound is attained.
\end{lemma}

\begin{proof}
We first obtain a derivative formula in natural units. Replace the
bits by spins taking values $1,-1$ with means $u=1-2p$, $v=1-2q$.
Complementing either bit preserves $B_z$, as does interchanging the
bits. We can take $1\ge u\ge v\ge0$. Put
$\Hb(u)=(\ln2)h((1-u)/2)$. If $c$ is the mean product of the spins,
their law is
\[
 m_{ij}=\tfrac14(1+iu+jv+ijc),\qquad i,j\in\{-1,1\},
 \qquad |u+v|-1\le c\le 1-|u-v|.
\]
Define
\[
 G_a=\max_c\left\{-\sum_{i,j}m_{ij}\ln m_{ij}+ac\right\},\qquad
 \B(a;u,v)=\tfrac12(G_a+G_{-a})-\Hb(u)-\Hb(v).
\]
Since the disagreement probability is $(1-c)/2$,
$\B(z\ln2/2;u,v)=(\ln2)B_z(p,q)$. Independence maximizes entropy
at $a=0$, so $\B(0;u,v)=0$.

Suppose initially that $1>u\ge v>0$. The feasible interval has
a point with all masses positive, namely $c=uv$. Mixing towards
this point has infinite right entropy derivative at either endpoint.
Strict concavity thus gives a unique interior maximizer. At this
point the derivative in $c$ vanishes:
\[
 0=a-\tfrac14\ln\frac{m_{++}m_{--}}{m_{+-}m_{-+}} .
\]
The numerator and denominator of the ratio, multiplied by $16$,
are $(1+c)^2-(u+v)^2$ and $(1-c)^2-(u-v)^2$. Subtracting and
adding them gives, with $r=\tanh(2a)$ for $a>0$,
\[
 r(1+c^2-u^2-v^2)=2(c-uv).
\]
Write $D_\pm=\sqrt{1-r^2+r^2(u^2+v^2)\pm2ruv}$. Both radicands
are positive since
$D_\pm^2=(1-r^2)(1-u^2)+(u\pm rv)^2$. The optimizer for $a$
is $c_a=(1-D_-)/r$, as the other root exceeds one. For $-a$ it
is $c_{-a}=(D_+-1)/r$. Differentiating the maximum gives
$dG_a/da=c_a$ by stationarity. Consequently
\begin{equation}\label{eq:derivative}
 \partial_a\B(a;u,v)=\frac{2-D_--D_+}{2r}.
\end{equation}
At $a=0$ the right side has limit zero since $c_a,c_{-a}\to uv$.

\smallskip
\noindent\emph{Keeping the entropy sum fixed.}
Write $x=u^2$, $y=v^2$ and $g_0=4/(D_-+D_+)^2$. Then $g_0\ge1$:
indeed
\[
 D_\pm^2=(1\pm ruv)^2-r^2(1-u^2)(1-v^2)
\]
and $1\pm ruv>0$. Put $S=D_-^{-1}+D_+^{-1}$. The identity
\[
 \frac{D_-^{-1}-D_+^{-1}}{S}
 =\frac{D_+^2-D_-^2}{(D_++D_-)^2}=g_0ruv
\]
shows exactly how the cross term in the radicals contributes. For
$K=\partial_a\B$ we obtain
\begin{align*}
 \partial_x K
   &=-\tfrac14\left(rS-\frac vu(D_-^{-1}-D_+^{-1})\right)
     =-\tfrac r4 S(1-g_0y),\\
 \partial_y K &=-\tfrac r4 S(1-g_0x).
\end{align*}
Now $d\Hb(\sqrt{x})/dx=-M(x)/2$, where
\[
 M(x)=\frac{\atanh\sqrt{x}}{\sqrt{x}}
     =\int_0^1\frac{dt}{1-xt^2},\qquad M(0)=1.
\]
Thus the derivatives of $K$ with respect to the first and second
entropies in nats are $rS/2$ times
$(1-g_0y)/M(x)$ and $(1-g_0x)/M(y)$, respectively.
The first is at least the second, since
\begin{align*}
 &(1-g_0y)M(y)-(1-g_0x)M(x)\\
 &\quad=(1-y)M(y)-(1-x)M(x)+(g_0-1)\big(xM(x)-yM(y)\big)\ge0 .
\end{align*}
Indeed $x/(1-xt^2)$ increases in $x$, while
$(1-x)/(1-xt^2)$ decreases, and $x\ge y$.

For total entropy at least one bit, decrease the smaller entropy
and increase the larger by the same amount until the latter reaches
one bit. The directional derivative of $K$ is nonpositive throughout
the interior of this segment. Integrating \eqref{eq:derivative}
from $0$ to $z\ln2/2$ preserves the comparison. The maximum defining
$G_a$ is continuous in the means, by parametrizing its interval
affinely by $[0,1]$ and using continuity of $-m\ln m$ at zero.
This includes the endpoints of the segment. Below one bit we can
make one bit deterministic, giving $B_z=0$. This proves the minimum
and its attainment.

\smallskip
\noindent\emph{Convexity on the minimizing boundary.}
By symmetry put $u=0$, $v=\tanh w$, $w>0$, and $C=\cosh(2a)$.
In \eqref{eq:derivative} the two radicals now coincide. Differentiation
in $v$ followed by integration gives
\[
 \partial_v\B(a;0,v)=
 -\int_0^a\frac{v\sinh(2s)}{\sqrt{1+v^2\sinh^2(2s)}}\,ds
 =-\tfrac12\big(\asinh(C\sinh w)-w\big).
\]
The differentiated integrand extends continuously to $s=0$;
in the last step substitute $\cosh(2s)$ and use
$v/\sqrt{1-v^2}=\sinh w$. Since $\Hb'(v)=-w$, the slope in bits
at $1+h((1-v)/2)$ is $(J(w)/w-1)/2$, with
$J(w)=\asinh(C\sinh w)$ and $a=z\ln2/2$. Here
\[
 J(0)=0,\qquad J''(w)=
 \frac{C(1-C^2)\sinh w}{(1+C^2\sinh^2 w)^{3/2}}\le0.
\]
Hence $J(w)/w$ increases as $w$ decreases, that is, as the total
entropy increases. Finally $w\le J(w)\le w+\ln C$, the upper
bound following from $\sinh(w+\ln C)\ge C\sinh w$.
The slope tends to zero at $w\to\infty$ and joins the constant
part of $f_z$ continuously.
\end{proof}

\subsection{One supporting line}

For $0<\xi<1/2$ put
\[
 b=\frac{2^{2z}\xi}{1-\xi+2^{2z}\xi},\qquad q=\frac{\xi+b}{2},
 \qquad s_\xi=1+h(q),
\]
using only parameters with $q<1/2$. When the first bit is fair,
take the conditional probabilities that the second is one to be
$\xi,b$ given first bit one and zero, respectively. The disagreement
probability is $(1+b-\xi)/2$. The odds ratio is
$\xi(1-b)/((1-\xi)b)=2^{-2z}$, so the stationarity calculation
above gives the disagreement optimum. Complementing the fair bit
gives the agreement optimum. Thus
\[
 f_z(s_\xi)=\frac{h(\xi)+h(b)}2-h(q)+\frac z2(b-\xi).
\]
Since $h'(\xi)-h'(b)=2z$ and $dq/d\xi=(1+db/d\xi)/2$, the
derivative of the right side with respect to $q$ is
$(h'(\xi)+h'(b))/2-h'(q)$. The tangent has coefficients
\begin{equation}\label{eq:tangent}
 a_\xi=\frac{h'(\xi)+h'(b)}{2h'(q)}-1,\qquad
 b_\xi=f_z(s_\xi)-a_\xi s_\xi,\qquad
 h'(q)=\log\frac{1-q}{q}.
\end{equation}

For clarity, all decimal inequalities involving logarithms of
rationals below can be checked by the same rational bounds. Scale
the argument by a power of two into $1\le u\le2$, put
$w=(u-1)/(u+1)$, and use
\begin{equation}\label{eq:logs}
 0\le\ln u-2\sum_{i=0}^{20}\frac{w^{2i+1}}{2i+1}
 \le\frac{2w^{43}}{43(1-w^2)} .
\end{equation}
This is the series for $2\atanh w$ with the remaining denominators
replaced by $43$. Divide by the corresponding interval for $\ln2$
and restore the integer shift. Interval additions use the sums of
endpoints, products the extremes of the four products, and reciprocals
the reversed reciprocals on intervals avoiding zero.

\begin{proof}[Proof of Theorem~\ref{thm:two}]
Take $z=\log(53/20)$ and $\xi_0=0.0281$. Denote the coefficients
in \eqref{eq:tangent} at $\xi_0$ by $a_0,b_0$. By
Lemma~\ref{lem:local}, $B_z(p,q)\ge a_0(h(p)+h(q))+b_0$.
Averaging in \eqref{eq:average} gives
\[
 (1+a_0)R\le L_z-b_0 .
\]
Substitution in \eqref{eq:tangent} using \eqref{eq:logs} gives
\begin{align*}
 0.15992569682&<a_0<0.15992569683,\\
 1.4601494941284&< R_*:=\frac{L_z-b_0}{1+a_0}<1.4601494941285 .
\end{align*}
Every code therefore has $R\le R_*<1.4601495<1.46015$, with the
same $R_*$ for every length.
\end{proof}

\section{Any number of senders}\label{sec:groups}

A sum of several bits has more than two possible values. To bias
two partial sums towards the middle, we need only compare two
samples of each. This replaces the exact optimization in
Lemma~\ref{lem:local} by a bound in terms of the chance of a tie.

Write $b_j(s)=2^{-j}\binom js$ for $0\le s\le j$. For $t\ge2$ let
$l=\lfloor t/2\rfloor$, $m=t-l$ and put
\begin{align*}
 \lambda&=\min_{1\le j<t}\log\frac{(j+1)(t-j+1)}{j(t-j)},&
 c_*&=\log\cosh(\lambda\ln2/4),\\
 \delta&=(h_t-h_m)/2,&
 u_j&=\log\frac{j}{2^\delta-1}\quad(j=l,m).
\end{align*}
The bound in Theorem~\ref{thm:all} is
\begin{equation}\label{eq:Ut}
 U_t=h_t-\frac{\eta\delta}{1+\eta},\qquad
 \eta=\frac{c_*(h_l-\delta)}{u_lu_m}.
\end{equation}
Adding an independent fair bit mixes two distinct translates and
strictly increases entropy. Subadditivity gives $h_t\le h_l+h_m$.
Hence $0<\delta\le h_l/2$, and $u_l,u_m>0$ since $h_l\le\log(l+1)$.

\begin{lemma}\label{lem:rank}
Let $P,Q$ be laws on $\{0,\ldots,l\}$ and $\{0,\ldots,m\}$, set
$\tau(P)=1-\sum_sP(s)^2$, and take $w=\log b_t$.
There is a coupling $\gamma$ with
\[
 H(\gamma)+\E_\gamma w(X+Y)
 \ \ge\ H(P)+H(Q)+\E_{P\otimes Q} w(X+Y)+c_*\,\tau(P)\tau(Q).
\]
\end{lemma}

\begin{proof}
Independently draw and sort two samples of each law, obtaining
$x_1\le x_2$ and $y_1\le y_2$. Choose a fair rank in the first
pair. If both pairs are strict, choose the opposite rank in the
second with probability $(1+\rho)/2$ and the same rank otherwise;
if either pair ties, choose the second rank independently and fairly.
Both ranks are marginally fair conditional on the sorted values, so
the output has the desired marginals. At $\rho=0$ the joint law is
$P\otimes Q$.

The entropy loss $H(P)+H(Q)-H(\gamma)$ equals
$D(\gamma\Vert P\otimes Q)$. Keeping the samples and both ranks
can only increase this divergence: factoring the two joint laws
by their common output map splits the divergence into that of the
outputs and an average of nonnegative conditional divergences.
The samples have the same law for both choices of bias, so this
upper bound is
\[
 \tau(P)\tau(Q)\big(1-h((1+\rho)/2)\big).
\]
For $1\le j<t$, the central second difference of $w$ at $j$ is
$\log(j(t-j)/((j+1)(t-j+1)))\le-\lambda$. Consequently
\begin{align*}
 &w(x_1+y_2)+w(x_2+y_1)-w(x_1+y_1)-w(x_2+y_2)\\
 &\quad=\sum_{a=x_1}^{x_2-1}\sum_{b=y_1}^{y_2-1}
       \big[2w(a+b+1)-w(a+b)-w(a+b+2)\big]\\
 &\quad\ge\lambda(x_2-x_1)(y_2-y_1).
\end{align*}
The change in expected score given the samples is $\rho/4$ times
the first line. On the strict event the gaps are at least one.
Taking $\rho=\tanh(\lambda\ln2/4)$ gives
$\rho\lambda/4-1+h((1+\rho)/2)=c_*$ by substituting
$(1+\rho)/2=2^{\lambda/4}/(2^{\lambda/4}+2^{-\lambda/4})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Complement each sender's whole word independently with probability
$1/2$. For every fixed set of signs, a collision after complementing
would give an original one by exchanging the two inputs of each
complemented sender. Divide the senders into groups of sizes $l,m$.
For these fixed signs each group sum determines its inputs by fixing
the other group. Addition on the product of group-sum supports is
injective as well.

Use independent uniform words and, still for fixed signs, apply
Lemma~\ref{lem:score} to the group sums with $w=\log b_t$.
The right side is zero. The histories are those of the two partial
sums, not lists of the individual bits. At position $i$ denote the
two conditional laws by $P,Q$, and their expected entropies over
histories and signs by $A_i,B_i$. The chain rule and group injectivity
give $\sum_i(A_i+B_i)=nR$. Averaging over all signs makes the
unconditional sum at this coordinate binomial, so
$\E\E_{P\otimes Q}w(X_i+Y_i)=-h_t$. Likewise $A_i\le h_l$ and
$B_i\le h_m$ by concavity.

For a law $P$ on $j+1$ letters compare with the law giving weight
$1$ to a distinguished letter and $2^{-u_j}$ to each other letter,
normalized by $2^\delta$. Averaging the cross-entropy bound over a
distinguished letter drawn from $P$ gives
$H(P)\le\delta+u_j\tau(P)$. The histories in Lemma~\ref{lem:couple}
are independent across groups, and so are the signs. Thus the
expected gain from Lemma~\ref{lem:rank} is at least
\[
 \frac{c_*}{u_lu_m}(A_i-\delta)_+(B_i-\delta)_+
 \ \ge\ \eta(A_i+B_i-h_m-\delta),
 \qquad x_+=\max(x,0).
\]
For the last inequality both positive parts are at most $M=h_m-\delta$.
Multiplying their nonnegative shortfalls from $M$ bounds their product
below by $M$ times their sum minus $M^2$. When the right-hand side
is positive, use $M\ge h_l-\delta$. Summing and dividing by $n$
in \eqref{eq:score} gives
$R-h_t+\eta(R-h_m-\delta)\le0$, which rearranges to
\eqref{eq:Ut}. Both $\eta$ and $\delta$ are positive.
\end{proof}

For $t=3$ the formula gives $U_3\simeq1.810735$. The separate
two-by-two matrix argument in \cite{RenyiTransition} gives the stronger
$h_3-\log(4/3)/(4\cosh(\pi^2/2))\simeq1.809786$; a different
argument there gives a gap uniform in $t$. The two-sample argument above loses a factor through the
minimum curvature $\lambda$, which tends to zero.

\section{The construction principle}\label{sec:principle}

A switch gives some symbols of one book a second version. It may
destroy unique decoding in one copy. Suppose, for example, that
the output determines the sum of a hidden flag and another sender's
score. In many copies, constraining the score vector to a fibre of
an integer matrix lets the receiver recover the image of the flag
vector. It is then enough to use one flag vector per image.

In detail, start with books of short length $w$ and size product $N$.
In one book choose an active subset $U$ and add a disjoint set $V$
of new symbols with $|V|=|U|$. The flag is $0$ on the original book
and $1$ on $V$; activity means membership in $U\cup V$. Write
$U\to V$ for this switch. A different sender assigns an integer score
to each symbol and may also assign a binary mask bit. We require the
following properties of the enlarged Cartesian product:
\begin{enumerate}
\item The short output determines the activity and the score mask bit.
\item The output determines the integer sum of the flag and the score.
\item The output together with the flag determines the whole tuple.
\end{enumerate}
With several switches use vectors in all three conditions. The
properties then concern the simultaneously enlarged product.

\begin{lemma}\label{lem:decoder}
Use $M$ copies, and fix an integer matrix $D$ with $M$ columns.
For each activity mask $I\subseteq[M]=\{1,\ldots,M\}$ keep exactly
one vector $f\in\{0,1\}^M$ supported on $I$ per distinct image $Df$,
allowing every label consistent with the mask and chosen vector.
For each score mask restrict the score sender to a nonempty fibre of
$s\mapsto Ds$ on its score vectors, allowing every label in that
fibre. These choices give a zero-error code.
\end{lemma}

\begin{proof}
The receiver knows $I$, the score mask and the vector $f+s$.
The fixed fibre for that score mask gives $Ds$. Subtracting it from
$D(f+s)$ yields $Df$, which determines $f$ for the given $I$.
The third property now gives every input. The representative for a
given mask and image is chosen before the labels; neither sender's
restriction depends on the other's symbols.
\end{proof}

Different switches may use different matrices on the same copies.
For disjoint active classes in one book, the activity masks are
disjoint and any supported choices of their flags are compatible.
For independent factors of a product book the choices multiply.
In either case the same subtraction decodes all flags when the
score restrictions act on distinct senders or independent factors.
For four senders we instead separate possible flag counts by intervals.

\section{The seven short codes}\label{sec:tables}

We give all the data for reconstructing the short products in
\cite[Sections~3.1--3.7]{BNOWW}. The two-sender seed is credited
there to Mattas and \"Osterg{\aa}rd \cite{MO}; see also
\cite[equation~(44)]{Yu}. For earlier small codes with three to
five senders see Kiviluoto and \"Osterg{\aa}rd \cite{KO}.
The six- to eight-sender seeds in \cite{BNOWW} use
Khachatrian and Martirossian \cite{KM}.

Each integer stands for its $w$ bits, least significant first,
including leading zeroes. The letters $A,B,\ldots$ denote books;
lowercase letters denote the chosen symbols. Scores not specified
are zero. Only the first table needs a score mask.

\paragraph{Two senders ($w=6$, $N=240$).}
\begin{align*}
 A&=\{3,4,7,10,14,17,21,27,32,36,42,49,56,59,60\},\\
 B&=\{8,9,16,18,24,29,30,31,32,33,34,39,45,47,54,55\}.
\end{align*}
Use $\{10,17,32\}\to\{31,46,53\}$ in $A$ and score one on
$\{29,30,31,45,47,54,55\}$ in $B$. The score mask records
$b\notin\{24,39\}$. On this mask seven symbols have each score.
For example $(10,29)$ and $(31,8)$ collide, giving the bitwise
integer sum $(1,1,1,2,1,0)$ in both cases. The two flags differ;
both flag-plus-score totals are one.

\paragraph{Three senders ($w=6$, $N=600$).}
\begin{align*}
 A&=\{3,4,7,24,27,28,32,35,36,56\},\\
 B&=\{0,2,12,14,16,18,30,33,45,47,49,51,56,61,63\},\\
 C&=\{9,21,42,54\}.
\end{align*}
Use $\{3,4,24,32\}\to\{31,39,59,60\}$ in $A$. Give score $+1$
to $\{47,61,63\}$ and $-1$ to $\{0,2,16\}$ in $B$.
For a uniform symbol of $B$ the score law on $-1,0,1$ is $(1,3,1)/5$.

\paragraph{Four senders ($w=4$, $N=128$).}
\[
 A=\{0,7,8,14\},\quad B=\{4,5,10,11\},\quad
 C=\{2,6,9,13\},\quad D=\{3,12\}.
\]
Use $\{0,14\}\to\{1,15\}$ in $A$ with combined score
$\mathbf 1_{\{b\in\{5,11\}\}}+2\mathbf 1_{\{c\in\{9,13\}\}}$.
Each indicator takes each value on two symbols of its own book.

\paragraph{Five senders ($w=4$, $N=192$).}
\begin{align*}
 A&=\{0,4,11\},\quad B=\{0,3,5,6,9,10,12,15\},\\
 C&=\{1,14\},\quad D=\{2,13\},\quad E=\{7,8\}.
\end{align*}
Use $0\to15$ in $A$ with score one on $\{3,9,10,15\}$ in $B$.

\paragraph{Six senders ($w=4$, $N=256$).}
\begin{align*}
 A&=\{0,2,8,10\},\quad B=\{1,2,13,14\},\quad C=\{0,15\},\\
 D&=\{5,10\},\quad E=\{3,12\},\quad F=\{6,9\}.
\end{align*}
Use $0\to15$ and $10\to5$ in $A$, with respective scores
$\mathbf 1_{\{c=15\}}$ and $\mathbf 1_{\{d=5\}}$.

\paragraph{Seven senders ($w=8$, $N=98\,304$).}
For sets of four-bit digits put $P\star Q=\{x+16y:x\in P,\ y\in Q\}$.
Take $J_0=\{0,2,8,10\}$ and $K_0=\{5,10\}$. The books are
\begin{align*}
 A&=J_0\star J_0,\\
 B&=\{17,18,29,30,33,34,45,46,209,210,221,222,225,226,237,238\},\\
 C&=\{0,240,255\},\quad D=\{15,240\},\quad E=K_0\star K_0,\\
 F&=\{51,60,195,204\},\quad G=\{102,105,150,153\}.
\end{align*}
Use $10\to5$ independently in both digits of $A$, each scored
by the indicator that the corresponding digit of $E$ equals $5$.
Use also $240\to15$ in $C$ with score $\mathbf 1_{\{d=15\}}$.
This gives three independent pairs of factors.

\paragraph{Eight senders ($w=6$, $N=8192$).}
\begin{align*}
 A&=\{0,8,16,24,32,40,48,56\},\quad B=\{2,16,38,52\},\\
 C&=\{0,63\},\quad D=\{9,54\},\quad E=\{18,27,36,45\},\\
 F&=\{21,28,35,42\},\quad G=\{7,56\},\quad H=\{14,49\}.
\end{align*}
Use $0\to63$ and $56\to7$ in $A$ with respective scores
$\mathbf 1_{\{c=63\}}$ and $\mathbf 1_{\{g=7\}}$.

\subsection{Finite verification}

Here is a reproducible integer check of the three properties.
For $x=\sum_{i=0}^{w-1}x_i2^i$ put
$V_t(x)=\sum_{i=0}^{w-1}x_i(t+1)^i$.
For a tuple $\mathbf x$ let $f(\mathbf x)$ be its flag vector and
$T(\mathbf x)$ the triple consisting of its activities, its score
mask (constant when absent), and the vector of flag-plus-score totals.
Use the following recursion, starting with empty arrays $S,F$
and the empty tuple. Write $A'_j$ for the enlarged books.
\begin{quote}
\small
$\operatorname{Visit}(\mathbf x)$, where $k$ is the length of $\mathbf x$:\\
\hspace*{1em}If $k<t$, visit $(\mathbf x,x)$ for each $x\in A'_{k+1}$ and return.\\
\hspace*{1em}Set $j=\sum_{i=1}^tV_t(x_i)$.\\
\hspace*{1em}If $j$ is new, set $S[j]=T(\mathbf x)$ and $F[j]=\varnothing$.\\
\hspace*{1em}Require $S[j]=T(\mathbf x)$ and $f(\mathbf x)\notin F[j]$.\\
\hspace*{1em}Insert $f(\mathbf x)$ into $F[j]$.
\end{quote}
The recursion terminates since $t-k$ decreases, and induction on
$t-k$ shows that every completion of the current prefix occurs once.
There is no carry in base $t+1$, so equal indices are exactly equal
outputs. After each insertion the stored triple is common to every
tuple seen at that index, and the set there has one distinct member
per such tuple. The two requirements therefore test precisely the
three properties, including collisions between simultaneous switches.

\begin{table}[ht]
\centering
\begin{tabular}{crrrrrrr}
\toprule
$|F[j]|\backslash t$ & 2&3&4&5&6&7&8\\
\midrule
1 &262&744&118&228&256&98\,304&8192\\
2 &13&48&37&14&64&40\,960&1024\\
4 &0&0&0&0&0&5632&0\\
8 &0&0&0&0&0&256&0\\
\midrule
Tuples &288&840&192&256&384&204\,800&10\,240\\
\bottomrule
\end{tabular}
\caption{Number of occupied indices of each multiplicity in the
finite verification. All requirements pass; unlisted multiplicities
have count zero. The last row is the weighted sum of the first four.}
\label{tab:classes}
\end{table}

Table~\ref{tab:classes} records the calculation. For instance, the
seven-sender product contains $25\cdot16\cdot4\cdot2\cdot4\cdot4\cdot4
=204\,800$ tuples. Checking each switch against the original books
alone would omit tuples having two or three flags set.

\subsection{Two copies and two parallel edges}

Assign the two copies of the two-sender table to parallel edges
with the same orientation. The incidence image records just the
sum of two bits, with opposite signs at the two vertices. For each
activity mask retain the lexicographically first flag pattern of
each weight. For each score mask keep a most frequent score weight.
When both positions are available the two choices are as in
Figure~\ref{fig:parallel}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,thick]
\node[circle,draw,inner sep=2.5pt] (s) at (0,0) {$u$};
\node[circle,draw,inner sep=2.5pt] (t) at (2.3,0) {$v$};
\draw[->] (s) to[bend left=35] node[above] {$1$} (t);
\draw[->] (s) to[bend right=35] node[below] {$2$} (t);
\node at (1.15,-1.06) {$D=\left(\begin{smallmatrix}-1&-1\\1&1\end{smallmatrix}\right)$};
\foreach \j/\txt in {0/0,1/1,2/2}{
 \node at (6.0+1.55*\j,1) {$\txt$};
}
\node[anchor=east] at (5.23,1) {weight};
\draw[thin] (3.4,.65)--(9.85,.65);
\node[anchor=east] at (5.23,.17) {flags};
\node[anchor=east] at (5.23,-.65) {scores};
\foreach \j/\txt in {0/00,1/01,2/11}{
 \node[draw,rounded corners=1pt,inner sep=3pt] at (6.0+1.55*\j,.17) {$\txt$};
}
\node[draw,rounded corners=1pt,inner sep=3pt] at (7.55,-.65) {$01,\ 10$};
\end{tikzpicture}
\caption{Full masks in the parallel-edge code. The flag sender uses
one representative in each column; the score sender uses a whole
column. Subtracting one from the received weight gives the flag weight.}
\label{fig:parallel}
\end{figure}

There are twelve inactive labels and three labels per active flag
in the first book. In the second book there are two off-mask labels
and seven per on-mask score. Sorting by mask size $0,1,2$ gives
\[
 12^2+2\cdot12\cdot3\cdot2+3^2\cdot3=315,\qquad
 2^2+2\cdot2\cdot7+7^2\cdot2=130.
\]
Thus all $40\,950$ sums are distinct by Lemma~\ref{lem:decoder}.

\section{Counting images and fibres}\label{sec:graphs}

Fix an arbitrary reference orientation of a loopless multigraph with
$M$ labelled edges. An incidence column is $+1$ at the head and
$-1$ at the tail. For a subset of the edges, orient an edge as
specified when its bit is one and reverse it otherwise. Its
contribution at bit zero is one at the reference tail, so the
indegree vector is a fixed translate of the image of the bits.

\subsection{Forests and activity}

The correspondence between forests and distinct score vectors is
classical \cite[p.~340]{Stanley}, \cite{KW}. The direction needed
here has a short deletion--contraction proof that also handles
parallel edges.

\begin{lemma}\label{lem:forest}
For a set $I$ of edge labels let $N_D(I)$ count the distinct $Df$
for binary vectors supported on $I$. Then $N_D(I)$ is at least the
number of forests contained in $I$, counting the empty forest.
\end{lemma}

\begin{proof}
Ignore edges outside $I$. A loop formed during contraction has zero
column and cannot belong to a forest, so delete it. For a nonloop
column $v$ let $S$ be the set of images without that edge. The full
image is $S\cup(S+v)$. On each line parallel to $v$ meeting $S$,
the last point of $S$ in direction $v$ gives a new point on translation.
The number of occupied lines equals the image count after contracting
the edge: adding its two endpoint coordinates has kernel $\mathbb Rv$
and maps the other columns to their contracted columns.
Thus the image count is at least the sum of the two smaller image
counts. Forests omitting the edge give the deletion count; contracting
the edge in forests containing it bijects them with forests of the
contraction, since adding the edge back creates no cycle precisely
when the contracted remainder is acyclic. Two parallel edges form
a cycle. Induction from the edgeless graph proves the bound.
\end{proof}

Let $p$ be the active fraction in the original book. Under uniform
unexpanded words the positions in $I$ are selected independently
with probability $p$. Each allowed flag vector has the same number
of labelings as the all-zero vector at that mask. The ratio of the
expanded to original book sizes is therefore
\begin{equation}\label{eq:forest-sum}
 \E N_D(I)\ \ge\ \sum_{F\ \mathrm{forest}} p^{|F|}.
\end{equation}
For two disjoint active classes of fraction $p$ each, choose two
graphs on the same labels. Conditional on the masks the two image
counts multiply. Averaging now gives the lower bound
\begin{equation}\label{eq:disjoint}
 \sum_{\substack{F_1,F_2\ \mathrm{forests}\\ F_1\cap F_2=\varnothing}}
     p^{|F_1|+|F_2|}.
\end{equation}
Indeed both inclusions are impossible if an edge occurs twice,
and for disjoint labels each specified edge has probability $p$
of its prescribed class.

\subsection{Nearly balanced orientations}

The balanced-orientation bound for even degrees is related to
Schrijver's count \cite{Schrijver}. Random restrictions of our graphs
also have odd degrees. The following pairing argument pays for the
possible imbalance at these vertices.

\begin{lemma}\label{lem:fibre}
Put $P_j=2^{-j}\binom j{\lfloor j/2\rfloor}$. For independent fair
orientations of a loopless multigraph with degrees $j_v$, some
indegree vector has probability at least $\prod_v P_{j_v}$. If
every degree is even, the balanced vector has at least this probability.
\end{lemma}

\begin{proof}
Set $s_v=\lfloor j_v/2\rfloor$ and let $o$ be the number of odd
vertices. Pair incident ends at each vertex, leaving one unpaired
at every odd vertex. At $v$ there are $j_v!/(2^{s_v}s_v!)$ choices.
Following paired ends partitions the edges into closed trails and
$o/2$ open trails, as can also be seen by treating the edge ends as
vertices and joining each end both to its mate on the edge and to its
local partner when present. The resulting components are paths or
cycles. Choosing trail directions gives at least $2^{o/2}$ distinct
orientations per system of pairings.

Each resulting orientation has in- and outdegrees differing by at
most one. Conversely, for each such orientation the number of
compatible pairings is $\prod_v\lceil j_v/2\rceil!$. At an even
vertex this pairs incoming ends bijectively with outgoing ends; at
an odd one it chooses the unpaired end on the larger side and
matches the rest. Every compatible pairing determines the directed
trails in the given orientation. There are at most $2^o$ possible
indegree vectors, one binary choice per odd vertex. Some vector
therefore occurs with probability at least
\[
 \frac{2^{o/2}}{2^o2^M}
 \prod_v\frac{j_v!}{2^{s_v}s_v!\lceil j_v/2\rceil!}
 =2^{-2M}\prod_v\binom{j_v}{s_v}
 =\prod_vP_{j_v},
\]
using $\sum_v s_v=M-o/2$. When $o=0$ the only vector counted is
balanced.
\end{proof}

On a $d$-regular graph with $V$ vertices define
\begin{equation}\label{eq:retention}
 Q(d,\beta,\nu)=\sum_{i=0}^d\binom di\beta^i(1-\beta)^{d-i}P_{\nu i},
 \qquad 0^0=1.
\end{equation}
For one fair score bit, the retained fraction of the score book is
at least $Q(d,1,1)^V$ by Lemma~\ref{lem:fibre}. For the two-sender
table it is at least $Q(d,7/8,1)^V$, and for the three-sender
table at least $Q(d,4/5,2)^V$. To see this, condition in the first
case on the score mask. The selected edges carry independent fair
bits and we keep a largest fibre for each mask.

In the three-sender case use a \emph{single} fibre $Ds=0$.
The score law is that of zero with probability $1/5$ and the sum
of two fair bits minus one with probability $4/5$. Independently
select edges with probability $4/5$ and double each selected edge,
using the same reference direction for its two copies. At a vertex
of selected degree $i$ the centred indegree is the indegree minus
$i$, precisely the corresponding entry of $Ds$. Thus balanced
orientations suffice. The mixture is used to count words; its
selection mask need not be revealed or even encoded.

In each random case Lemma~\ref{lem:fibre} gives the conditional
bound $\prod_v P_{\nu D_v}$, with $D_v$ the degree after selection
but before doubling. Each factor decreases weakly in the independent
edge indicators since $P_{2k+2}=P_{2k+1}\le P_{2k}$. For two
decreasing functions of one indicator of mean $\beta$, their covariance
is $\beta(1-\beta)$ times the product of their differences between
one and zero, hence nonnegative. For several indicators condition
on the last one, apply induction to the others, and apply the
one-indicator inequality to the conditional means. Products of
nonnegative decreasing functions are decreasing, so iteration gives
\[
 \E\prod_v P_{\nu D_v}\ \ge\ \prod_v\E P_{\nu D_v}
 =Q(d,\beta,\nu)^V .
\]

\subsection{A regular graph with many large trees}

It suffices to count forests with one tree on most vertices and all
other vertices isolated. Place $L$ vertices on each side of a
bipartition and give each $d$ distinguishable ends. A uniform
bijection from the $M=dL$ left ends to the right ends gives a regular
multigraph whose edges are labelled by the left ends.

\begin{lemma}\label{lem:tree}
For $d\ge2$ and $2\le K\le L$, set $r=2K-1$. The expected number
of trees on $K$ vertices of each side, counting parallel edges as
distinct choices, is
\begin{equation}\label{eq:tree}
 Z=\binom LK^2 (K-1)!^2 d^{2K}
       \binom{(d-1)K}{K-1}^{\!2}\frac{(M-r)!}{M!}.
\end{equation}
\end{lemma}

\begin{proof}
On fixed labelled sets of $a,b$ vertices, the number of bipartite
trees with prescribed positive degrees $j_v$ summing to $a+b-1$
on each side is
\[
 \frac{(a-1)!(b-1)!}{\prod_v(j_v-1)!}.
\]
For a star the expression is one. Otherwise a vertex of prescribed
degree one exists by the total degree. Fix such a vertex, say on
the left, and remove it. Its right neighbour must have degree at
least two. For each possible neighbour the induction count is
the displayed expression times $(j_v-1)/(a-1)$, and these ratios
sum to one. The right-leaf case interchanges the two sides.

Choose the two $K$-sets. At each vertex assign distinct ends to
the incident tree edges in $d!/(d-j_v)!$ ways, interpreted as zero
if $j_v>d$. Dividing by $(j_v-1)!$ gives $d\binom{d-1}{j_v-1}$.
On each side $\sum(j_v-1)=K-1$, so summing the product of these
terms extracts the coefficient of $x^{K-1}$ in
$d^K(1+x)^{(d-1)K}$. Each assignment prescribes $r$ distinct
matched pairs, leaving $(M-r)!$ bijections out of $M!$. Conversely,
each labelled tree in a matching specifies its vertices, underlying
simple tree and assigned ends uniquely. There is no ordering factor
for the $r$ edges. This proves \eqref{eq:tree}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.35cm,y=.87cm,font=\small,
  vtx/.style={circle,draw,fill=white,inner sep=1.6pt}]
\foreach \i in {1,2,3}{
 \node[vtx] (l\i) at (0,3-\i) {$a_{\i}$};
 \node[vtx] (r\i) at (2.5,3-\i) {$b_{\i}$};
 \foreach \j in {1,2}{
  \coordinate (l\i\j) at (.54,{3-\i+.38*(1.5-\j)});
  \coordinate (r\i\j) at (1.96,{3-\i+.38*(1.5-\j)});
  \draw[thin] (l\i)--(l\i\j) (r\i)--(r\i\j);
  \fill (l\i\j) circle (1.6pt) (r\i\j) circle (1.6pt);
 }
}
\draw[very thick] (l11)--(r11) (l12)--(r21) (l21)--(r22);
\draw[->,>=Stealth] (3,1)--(4.2,1);
\node[above] at (3.6,1) {merge ends};
\foreach \i in {1,2,3}{
 \node[vtx] (u\i) at (4.7,3-\i) {$a_{\i}$};
 \node[vtx] (v\i) at (6.55,3-\i) {$b_{\i}$};
}
\draw[very thick] (u1)--(v1) (u1)--(v2) (u2)--(v2);
\end{tikzpicture}
\caption{A prescribed partial matching for $L=3$, $d=2$, $K=2$.
Three matched pairs specify the tree. The other three pairs can
be completed in $3!$ ways, even if a completion adds a parallel edge.}
\label{fig:tree}
\end{figure}

\section{Rates}\label{sec:rates}

Some matching contains at least $Z$ of the forests counted in
Lemma~\ref{lem:tree}. Combining \eqref{eq:forest-sum} and
\eqref{eq:retention}, one switch increases the product of book
sizes by a factor of at least $p^r Z Q(d,\beta,\nu)^{2L}$ relative
to $N^M$. For two disjoint switches use two such graphs and
uniformly permute the edge labels of the second. Each pair of
counted forests has disjoint labels with probability
\[
 \Pi_r=\frac{\binom{M-r}{r}}{\binom Mr}\qquad(2r\le M).
\]
Averaging \eqref{eq:disjoint} gives a permutation for which the
factor is at least the square of the one-switch estimate times
$\Pi_r$. The score bounds hold for every permutation.

\subsection{Finite losses in the graph estimates}

Put $x=K/L$, $y=2K/M$, $g(s)=s\log s$ for $s>0$, and $g(0)=0$.
Define
\begin{align}
 T&=-g(1-x)+x\log(dp)+x\big[g(d-1)-g(d-2)\big]
      +\tfrac12\big[g(d-2x)-g(d)\big],\label{eq:T}\\
 G&=\tfrac2d\big(T+\log Q(d,\beta,\nu)\big),\qquad
 J=2G+2g(1-y)-g(1-2y).\label{eq:G}
\end{align}
Use $J$ only when $4K\le M$. The gain in bits per short copy
means $M^{-1}$ times the logarithm of the product multiplier.

\begin{lemma}\label{lem:gain}
For a single switch the construction permits gain at least
$G-6\log(M+1)/M$. For two disjoint switches it permits gain at least
$J-13\log(M+1)/M$ when $4K\le M$.
\end{lemma}

\begin{proof}
For $0\le k\le n$, $n>0$, the binomial law of parameter $k/n$
has a mode at $k$ by ratios of adjacent probabilities, with the
endpoint laws deterministic. Its mass there is between $1/(n+1)$
and $1$, whence
\begin{equation}\label{eq:mode}
 \frac{2^{nh(k/n)}}{n+1}\le\binom nk\le 2^{nh(k/n)} .
\end{equation}
Set $D_0=(d-1)K$. Replacing
$\binom{D_0}{K-1}$ by $K\binom{D_0}{K}/(D_0-K+1)$ in \eqref{eq:tree}
gives
\[
 Z=\left[\frac{\binom LK d^K\binom{D_0}K}{(d-2)K+1}\right]^2
       \frac{M-2K+1}{\binom{M}{2K}\binom{2K}K}.
\]
Use the lower estimate of \eqref{eq:mode} above the fraction
bars and the upper estimate below. Since $(M-2K+1)/p\ge1$ and
$(L+1)(D_0+1)((d-2)K+1)\le(M+1)^3$, we obtain
\begin{align*}
 \log(p^r Z)
 &\ge 2Lh(x)+2K\log(dp)+2D_0 h(1/(d-1))\\
 &\hspace{2em}{}-Mh(y)-2K-6\log(M+1)\\
 &=2LT-6\log(M+1).
\end{align*}
The last identity uses
$n h(k/n)=g(n)-g(k)-g(n-k)$ and $g(2x)=2g(x)+2x$.
Adding $2L\log Q(d,\beta,\nu)$ and dividing by $M$ proves the
single-switch estimate.

The probability $\Pi_r$ decreases with $r$: take initial segments
of two independent uniform permutations. Since $r=2K-1$,
\begin{align*}
 \log\Pi_r&\ge \log\binom{M-2K}{2K}-\log\binom M{2K}\\
 &\ge (M-2K)h\left(\frac{2K}{M-2K}\right)-Mh(y)-\log(M+1)\\
 &=M\big[2g(1-y)-g(1-2y)\big]-\log(M+1).
\end{align*}
Combining this with two single-switch estimates gives the second
claim.
\end{proof}

\subsection{Four senders}

Use $M=101$ copies. If $i$ copies are active, set precisely the
first $44k$ active flags to one for any $0\le k\le\lfloor i/44\rfloor$.
Retain the words of $B,C$ with indicator counts in $[42,59]$ and
$[44,57]$, respectively. These are independent restrictions. The
combined score summed over the $101$ copies varies by at most
$17+2\cdot13=43$. Its translates by multiples of $44$ are disjoint,
so the total flag-plus-score sum determines $k$. The activity mask
then recovers the flags, and the third short-table property decodes
the tuple.

Put $W(a)=\sum_{i=a}^{101-a}\binom{101}i$. There are two choices of
label for each prescribed activity and flag in $A$, two per indicator
in each of $B,C$, and two unrestricted symbols in $D$. Thus the
product of sizes is
\begin{equation}\label{eq:four}
 N_4'=2^{404}\left(\sum_{i=0}^{101}\binom{101}i
        (1+\lfloor i/44\rfloor)\right) W(42)W(44).
\end{equation}

\subsection{Parameters}

In Table~\ref{tab:parameters}, the notation $G(d,j,p,\beta,\nu)$
means \eqref{eq:G} with $x=1-j/10\,000$; use the same convention
for $J$ and take $\beta=\nu=1$ when omitted. The active fractions
are read from the unexpanded books. For $t=7$ the two digits of
$A$ contribute separately, as does the switch in $C$.
\begin{table}[ht]
\centering
\begin{tabular}{clc}
\toprule
$t$ & Gain expression $E_t$ & Estimate $r_t$ (truncated)\\
\midrule
2 & $G(90,203,1/5,7/8,1)$ & 1.320435636\\
3 & $G(41,222,2/5,4/5,2)$ & 1.543858741\\
4 & \textnormal{see \eqref{eq:four}} & 1.751420077\\
5 & $G(38,287,1/3)$ & 1.905788325\\
6 & $J(70,215,1/4)$ & 2.010472654\\
7 & $2G(66,221,1/4)+G(38,287,1/3)$ & 2.083286694\\
8 & $J(268,110,1/8)$ & 2.168442184\\
\bottomrule
\end{tabular}
\caption{The estimate is $r_t=(\log N+E_t)/w$ in the graph rows
and $r_4=(\log N_4')/404$. In the graph rows $r_t$ is a limiting
lower estimate, before the finite losses of Lemma~\ref{lem:gain}.}
\label{tab:parameters}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:rates}]
The rational bounds \eqref{eq:logs} with \eqref{eq:retention},
\eqref{eq:T}--\eqref{eq:G} and \eqref{eq:four} place each $r_t$
strictly between its displayed truncation and that truncation plus
$10^{-9}$. In particular each exceeds the last column of
Table~\ref{tab:rates} by more than $25\cdot10^{-9}$. For the graph
rows take $L=10^9$ and $K=xL$, an integer. All degrees satisfy
$38\le d\le268$, so $M\ge38\cdot10^9$ and $M+1<2^{38}$.
The loss per copy is less than $6\cdot10^{-9}$ for each $G$ and
$13\cdot10^{-9}$ for each $J$. For seven senders repeat the
independent factors to the common length $1254L$ copies, a multiple
of both $66L$ and $38L$. This preserves their gains per copy.
Even their combined loss is less than $18\cdot10^{-9}$ before
division by $w$. The four-sender construction is finite already.
\end{proof}

\subsection{A shorter explicit two-sender code}

The averaging argument need not find a convenient graph. At a
slightly smaller rate we can prescribe the graph itself. Use the
complete graph on $108$ vertices, orient from the smaller to the
larger label, and order edges lexicographically. Use the first
representative of each flag image and the lexicographically first
image of largest score fibre for each score mask.

For the complete graph on $s$ vertices put
$T_s=5^s\sum_{F\ \mathrm{forest}}5^{-|F|}$. Every forest contributes
$5$ per component, including singletons. Separating the component
of vertex one gives
\[
 T_0=1,\qquad
 T_s=5\sum_{i=1}^s\binom{s-1}{i-1}c_iT_{s-i},\qquad
 c_1=1,\quad c_i=i^{i-2}\quad(i\ge2).
\]
Indeed a tree on $i\ge2$ labels is encoded by the list of neighbours
of the smallest leaf as it is successively removed until two vertices
remain. Each vertex occurs its degree minus one times in the list:
all incident edges except its last are removed at the other endpoint.
Thus the inverse takes the least remaining label absent from the
remaining list, joins it to the first entry, and deletes the label
and entry. Join the last two labels. There is always an absent label,
and reversing these steps attaches one leaf at a time, giving a tree
for every list.

With $M=\binom{108}2=5778$, the length is $6M=34\,668$. By
\eqref{eq:forest-sum} and \eqref{eq:retention} the product is at least
$240^M T_{108}5^{-108}Q(107,7/8,1)^{108}$. Taking its logarithm by
\eqref{eq:logs} and dividing by $6M$ gives a lower bound greater
than $1.3201740$.

\subsection{More senders}

For comparison with the recursive constructions of
Chang and Weldon \cite{CW} and Khachatrian and Martirossian \cite{KM},
put $L_0=0$, $L_1=1$, take $L_2,\ldots,L_8$ from
Table~\ref{tab:rates}, and for $t>8$ set
\[
 L_t=\max_{\substack{a,b\ge0\\a+b=t-1}}\frac{1+L_a+L_b}{2}.
\]
Then $C_0(t)\ge L_t$. Indeed, equalize the two old lengths by
repetition, using an empty group of sum zero when necessary.
Send $(x,x)$ in the first group, $(y,\1-y)$ in the second,
and $(z,0)$ for a new unrestricted binary word. Adding the received
halves gives $2\sum x+z+b\1$. Parity determines $z$, then both
old sums can be recovered. The size product multiplies by the
number of possible $z$ and the length doubles, giving the recurrence.

\section{Limits of the one-coordinate bound and open problems}
\label{sec:limits}

Optimizing the choices in \eqref{eq:tangent} changes the bound
by less than $0.000002$. In fact one can bracket the
best scalar bound without certifying a numerical optimizer.

\begin{proposition}\label{prop:limit}
Let $R_{\mathrm{loc}}$ be the supremum of $s\in[0,2]$ satisfying
$s+f_z(s)\le L_z$ for every $z>0$. Then
\[
 1.460148<R_{\mathrm{loc}}<1.460148030 .
\]
\end{proposition}
\begin{proof}
With $z=\log(2.645)$ and $\xi=0.02779$, the tangent in
\eqref{eq:tangent} gives $(L_z-b_\xi)/(1+a_\xi)<1.460148030$
by \eqref{eq:logs}. For the other direction take a fair first bit
and a second bit of mean $q=0.09722848$. Their entropy sum
$s=1+h(q)$ exceeds $1.460148$. Parameterize the two conditional
probabilities as $q-v,q+v$ in the order used for the tangent.
For $z>0$ it suffices to take $0\le v\le q$, since reversing the
sign preserves entropy and the positive sign favours disagreement.
Write $d=1/2+v$ and
\[
 D(v)=h(d)-d-\tfrac12\big(h(q-v)+h(q+v)\big).
\]
On the interior, convexity of the reciprocal gives
\[
 (\ln2)D''(v)\ge
 \frac1{q(1-q)-v^2}-\frac1{1/4-v^2}\ge0.
\]
Indeed the two positive denominators
$(q\pm v)(1-q\mp v)$ average to $q(1-q)-v^2$.
At $v_0=0.06943725$, \eqref{eq:logs} gives
$D(v_0)>2.8\cdot10^{-8}$ and $|D'(v_0)|<6\cdot10^{-9}$.
The tangent there is positive on $[0,q]$, so $D(v)\ge0$.
The joint entropy is therefore at most $h(d)+1-d$. Adding $zd$
gives at most $\log(2+2^z)$, by comparison of the law
$((1-d)/2,d,(1-d)/2)$ with the law proportional to $(1,2^z,1)$.
This holds for every $v$ and $z$. Since the first bit is fair,
the two maxima defining $B_z$ coincide, giving $s+f_z(s)\le L_z$.
\end{proof}

The entropy sum $s$ of this proposition is feasible for a single
pair of bits. A code has to pass the same decoding test after fixing
any common set of positions in both words. Appendix~\ref{app:residual}
uses this restriction to obtain $C_0(2)<1.460132$, excluding even
asymptotic attainment of $R_{\mathrm{loc}}$.

Can a block version of Lemma~\ref{lem:couple} use the restrictions
on several letters at once? Another test is the corner where the
first rate tends to one. The second can reach at least $0.2563$
in the limit by Wiman \cite[Corollary~1.1]{Wiman} and is at most
$0.4228$ by Austrin et al.\ \cite[Theorem~1]{AKKN2}. It would
be useful to retain the two entropy budgets separately in the
opposite-order argument. Finally, is there a computable
channel quantity, additive under parallel composition and monotone
under exact simulation by separate encoders and a decoder, which
bounds the sum rate below $1.46015$ on the two-sender adder?
Here the normalization is $\log|\mathcal X|$ on a noiseless channel
with joint input alphabet $\mathcal X$.

\section*{Disclosure of AI use}
Generative AI tools were used in the preparation of this
manuscript, including drafting, proof development and checking,
creating diagrams, and writing verification code. The mathematical claims and
computational checks are distinguished in the text.

\appendix
\section{A second constraint from residual codes}\label{app:residual}

Take independent uniform words $X,Y$ on the original two books.
The opposite orders compare different pieces of the two words.
Revealing the same coordinates of both gives another inequality,
because the unrevealed words must themselves form a zero-error code.

\subsection{A loss at one coordinate}

Suppose independent bits $X',Y'$ have entropies $A,B$ and parity
$P$. Both $X'+Y'$ and $X'+1-Y'$ reveal $P$. On each parity class
one sum is constant and the other identifies the pair. Consequently
\begin{equation}\label{eq:parity}
 \frac{H(X'+Y')+H(X'+1-Y')}{2}
 =\frac{A+B+H(P)}2\le A+B-\frac{AB}2.
\end{equation}
For the inequality, define $\Delta(x)=1-h((1-x)/2)$.
Integrating the power series for $\atanh x$ gives
\[
 \Delta(x)=\sum_{j\ge1}\frac{x^{2j}}{(\ln2)\,2j(2j-1)}
 \quad(0\le x\le1),
\]
where monotone convergence and continuity give the endpoint. The
coefficients sum to one. For two independent indices sampled from
these coefficients, the differences of the corresponding powers
of $x$ and of $y$ have the same weak sign when $0\le x,y\le1$.
The expected product of the differences equals
$2(\Delta(xy)-\Delta(x)\Delta(y))$, hence is nonnegative. Taking
$x,y$ to be the absolute spin means, the absolute bias of the parity
is $xy$. Thus $1-H(P)\ge(1-A)(1-B)$, proving \eqref{eq:parity}.

\subsection{Random common positions}

Reveal each coordinate independently with probability $1-v$, and
let $S$ be the resulting set, independent of both words. Set
\[
 T(v)=\frac1n\E_S[H(X\mid X_S)+H(Y\mid Y_S)],\qquad
 F(v)=T(v)/v\quad(v>0).
\]
When defining the next quantities choose a uniform coordinate $i$
and draw $S$ only on the other positions. Let $A,B$ be the
entropies of the conditional laws of $X_i,Y_i$ given their respective
\emph{realized} patterns on $S$. Write $U(v)=\E(A+B)$ and
$W(v)=\E(AB)$. Then
\begin{equation}\label{eq:residual}
 T'(v)=U(v),\qquad F(v)\le U(v)-W(v)/2 .
\end{equation}
For the derivative, give every coordinate its own withholding
probability $v_i$. The expectation is affine in each separately,
and differentiation in $v_i$ subtracts the result with $i$ revealed
from that with $i$ withheld. The chain rule gives the two expected
conditional bit entropies divided by $n$. Summing on the diagonal
proves the identity, with $T(0)=0$ and $F(1)=R$.

For the inequality fix $S$ and both revealed patterns of positive
probability. The residual words are independent because the
conditioning event is a product. Both residual sum maps are
injective, by adjoining the fixed patterns and using the original
two injectivities. Each sum therefore has the residual joint
entropy. Bound each by the sum of its coordinate entropies and
average the two bounds using \eqref{eq:parity}. On averaging over
patterns and sets, position $i$ contributes only when withheld,
an event of probability $v$ independent of the choices at other
positions. Division by $v$ proves \eqref{eq:residual}.

\subsection{Comparing the two experiments}

Randomize the coordinate order in \eqref{eq:average} by giving each
position an independent uniform time in $[0,1]$. At the uniform
coordinate let $s$ be the sum of the two opposite-history entropies.
For $k=0.423$ put
\[
 D_*=\E(1+k-s)_+,\qquad d(v)=\E[(k-A)_++(k-B)_+].
\]
For $a,b\in[0,1]$, $(1+k-a-b)_+\ge(k-a)_++(k-b)_+$:
if both are below $k$, use $1\ge k$, and if only one is below,
use the other one's upper bound of one. Conditional on the current
time, past and future each give a random subset of the other
coordinates, with complementary withholding parameters. Integrate
the two separate positive parts over time, reversing the parameter
in one of the integrals, to get
\begin{equation}\label{eq:deficit}
 D_*\ge\int_0^1 d(v)\,dv .
\end{equation}
This uses only the separate marginal laws of the two histories.

Since $AB\ge A+B-1$, \eqref{eq:residual} gives
$vF'=U-F\ge F-1$. Hence $(F-1)/v$ is nondecreasing and
$F(1/2)\le(1+R)/2$. A second estimate is
\[
 AB\ge k(A+B)-k^2-(1-k)\big[(k-A)_++(k-B)_+\big],
\]
by bounding the negative part of $(A-k)(B-k)$. Substituting in
\eqref{eq:residual} gives
\[
 vF'\ge a(F-k)-e\,d(v),\qquad
 a=\frac{k}{2-k},\quad e=\frac{1-k}{2-k}.
\]
Integrate the derivative of $(F-k)v^{-a}$ from $v$ to $1/2$.
Since $U\ge2k-d$, for $0<v<1/2$ we have
\begin{align*}
 2k-\frac1v\int_0^v d(u)\,du
 &\le F(v)\\
 &\le k+(2v)^a\left(\frac{1+R}2-k\right)
       + e\int_v^{1/2}\left(\frac vu\right)^a d(u)\,\frac{du}{u}.
\end{align*}
Multiply by $v$, use $e(v/u)^{a+1}\le1$ on the last interval
and apply \eqref{eq:deficit}. This gives
\begin{equation}\label{eq:loss}
 D_*\ge v\left[k-(2v)^a\left(\frac{1+R}2-k\right)\right].
\end{equation}

Return to $z=\log(53/20)$. With $\xi_1=0.0206$, denote the
coefficients in \eqref{eq:tangent} by $a_1,b_1$. From \eqref{eq:logs},
\[
 0<a_1<a_0<0.16,\qquad
 a_0-a_1>0.013,\qquad \frac{b_1-b_0}{a_0-a_1}>1+k.
\]
Taking the larger of the two supporting lines gives
$f_z(s)\ge a_0s+b_0+(a_0-a_1)(1+k-s)_+$. Thus
\eqref{eq:average} yields $R\le R_*-(a_0-a_1)D_* /(1+a_0)$.
In \eqref{eq:loss} use $(1+R)/2<1.2301$ and $v=0.018$.
Since $a=423/1577$ and $0.036^{423}<0.411^{1577}$ by integer
comparison, we get
\[
 D_*>0.018[0.423-0.411(1.2301-0.423)]>0.00164 .
\]
The uniform estimate
\[
 C_0(2)\le 1.4601495-\frac{0.013\cdot0.00164}{1.16}<1.460132
\]
excludes the scalar optimum of Proposition~\ref{prop:limit}.

\end{document}